\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\ord}{v_p}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\allowdisplaybreaks[1]
\title[Weighted Delannoy and Ap\'ery sums]{Prime-power congruences for weighted Delannoy and Ap\'ery sums}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{December 28, 2026}
\hypersetup{pdftitle={Prime-power congruences for weighted Delannoy and Apéry sums},pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\begin{document}
\begin{abstract}
We study the sums of the first $N$ cubes and fourth powers of Delannoy
polynomials with weights $2k+1$. For every odd prime $p$ and every
$p$-adic parameter $x$ with $x(x+1)$ a unit, we compare the sums at
$pn$ and $n$ modulo $p^{2+2v_p(n)}$. A mixed cubic formula explains
the quadratic character, including its vanishing. The proof uses
Gauss congruences for coefficients of two rational functions.
We also recover the linear and quadratic congruences, obtain bounds for
alternating Ap\'ery and Delannoy sums and determine their reduced
denominators at $1/4$ and $-1/4$, respectively. Finally a discrete Wronskian
gives exact $3$-adic valuations for two alternating sums of Ap\'ery
numbers. These results address Conjectures 63 and 64 in Z.-W. Sun's
2019 collection.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Put $B_{k,j}=\binom{k}{j}\binom{k+j}{j}$ for $k,j\ge0$, with the usual
zero convention for out-of-range lower indices. Define
\[
 D_k(x)=\sum_{j=0}^k B_{k,j}x^j,\qquad
 A_k(x)=\sum_{j=0}^k B_{k,j}^2x^j .
\]
The weight $2k+1$ converts products of these binomial coefficients
into sums in which the length $N$ occurs as an explicit factor.
Sun's questions \cite[pp.~55--57]{sun} ask how much additional
divisibility survives when $N$ is replaced by $pN$.

For $N,d\ge1$ write
\begin{align*}
 T_d(N,x)&=\sum_{0\le k<N}(2k+1)D_k(x)^d,\\
 M(N,x,y)&=\sum_{0\le k<N}(2k+1)D_k(x)^2 D_k(y),\\
 E(N,x)&=\sum_{0\le k<N}(-1)^k(2k+1)A_k(x),\\
 L(N,x)&=\sum_{0\le k<N}(-1)^k(2k+1)D_k(x)^3.
\end{align*}
For a prime $p$ we normalize $\ord(p)=1$ and put $\ord(0)=+\infty$.
For odd $p$ the symbol $\leg{z}$ is the Legendre symbol of the
reduction of $z\in\Zp$, taking value zero at zero. All congruences
are in $\Zp$. Write $r=1+\ord(n)$ when comparing $pn$ with $n$.

\subsection{Main results}
\begin{thm}[Mixed cubes and fourth powers]\label{main}
Let $p$ be odd, $n\ge1$ and $x,y\in\Zp$, with $a_0=x(x+1)$ a unit.
Then
\begin{align}
 M(pn,x,y)&\equiv p\leg{y(y-4a_0)} M(n,x,y)\pmod {p^{2r}},\label{mixed}\\
 T_4(pn,x)&\equiv pT_4(n,x)\pmod {p^{2r}}.\label{four}
\end{align}
In particular,
\begin{equation}\label{three}
 T_3(pn,x)\equiv p\leg{-4x-3}T_3(n,x)\pmod {p^{2r}}.
\end{equation}
\end{thm}
The proof in Section~\ref{mixedproof} covers $p\mid y(y-4a_0)$
without division by the discriminant. The specialization $y=x$ gives
\eqref{three} since $y(y-4a_0)=x^2(-4x-3)$.

\begin{thm}[First and second powers, Zhang]\label{low}
For any prime $p$, any $n\ge1$ and any $x\in\Zp$ one has
\begin{align}
 T_1(pn,x)&\equiv p T_1(n,x)\pmod {p^{2r}} &&(x\in\Zp^\times),\label{one}\\
 T_2(pn,x)&\equiv p^2 T_2(n,x)\pmod {p^{3r}}.\label{two}
\end{align}
\end{thm}
Zhang \cite[Theorem 0.1]{zhang} established these formulas.
Section~\ref{lowproof} gives proofs with the same coefficient estimates
as in Theorem~\ref{main}. Together the two theorems give (4.13)--(4.16)
of \cite[Conjecture 63]{sun}. Indeed, dividing the differences by
$n^2$ in degrees one, three and four subtracts $2v_p(n)$ from
the valuation, leaving at least two. In degree two, division by
$n^3$ leaves at least three. For $p=2$ there is no $x$ for which
$x(x+1)$ is a unit.

\begin{thm}[Alternating sums]\label{alt}
Let $p$ be a prime, $N\ge1$ and $x\in\Zp$. Then $E(N,x)/N$ and $L(N,x)/N$
are in $\Zp$. Moreover,
\begin{align}
 \ord(E(N,x))&\ge 2\ord(N) &&\text{if }4x\equiv1\pmod p,\label{apos}\\
 \ord(L(N,x))&\ge 2\ord(N) &&\text{if }4x\equiv-1\pmod p.\label{dneg}
\end{align}
For odd $p$, $x\in\Zp^\times$ and $n\ge1$,
\begin{equation}\label{Etower}
 E(pn,x)\equiv p\leg{1-4x}E(n,x)\pmod{p^{2r}}.
\end{equation}
\end{thm}
The proof is in Section~\ref{altproof}. In particular the two
valuations after division by $N$ are at least
$\min\{\ord(N),\ord(4x-1)\}$ and
$\min\{\ord(N),\ord(4x+1)\}$, respectively.
This gives part (ii) of \cite[Conjecture 64]{sun}, with a stronger
lower bound when the second argument of the minimum is positive.

\begin{cor}[Reduced denominators]\label{den}
For each $N\ge1$ the positive denominators in lowest terms of
$E(N,1/4)/N^2$ and $L(N,-1/4)/N^2$ are, respectively,
\[
  2^{2v_2(N!)}\qquad\text{and}\qquad
  2^{3(N-1+v_2(N!))-v_2(N)} .
\]
\end{cor}
Section~\ref{denproof} proves the corollary, which is part (i) of
\cite[Conjecture 64]{sun}.

\begin{thm}[Exact valuations at three]\label{thm:third}
For $N\ge1$ put $J(N)=\sum_{k=0}^{N-1}(-1)^k(2k+1)^3 A_k(1)$. Then
\begin{equation}\label{v3goal}
 v_3(E(N,1))=3v_3(N),\qquad v_3(J(N))=3v_3(N)+2\mathbf{1}_{3\mid N},
\end{equation}
where the indicator is one for multiples of three and zero otherwise.
\end{thm}
Section~\ref{thirdproof} proves Theorem~\ref{thm:third}. This gives
part (iii) of \cite[Conjecture 64]{sun}, and determines the second
valuation also when $3\nmid N$.

\subsection{Earlier work and scope}
Parts (i) and (ii) of Conjecture 64 originate in
\cite[Conjecture 4.3]{apoly}. The 2019 formulation omits additional
predictions there about numerators and prime-power residues.
Part (iii) appears in \cite[Conjecture 4.2]{gpol}. For the related
weight $(t_k+3t_k^3)/4$ with $t_k=2k+1$, Sun
\cite[Theorem 2.4]{gpol} proved divisibility by $N^3$.
Xia and Sun \cite[Theorem 1.1]{xia} considered arbitrary
positive odd powers of $t_k$ for prime lengths greater than three.
Our valuation argument uses a second solution to an inhomogeneous
Ap\'ery recurrence to separate the two weights at the prime three.

For $n=1$ the first two powers were treated by Sun, as noted in
\cite[Remark 63]{sun}. Guo \cite[Theorems 1.2--1.4]{guo} obtained the cubic and quartic
binomial expansions, the prime-length congruences and an alternating
cubic congruence. Guo and Zeng \cite[Theorem 1.1]{gz} treated the
alternating Ap\'ery polynomial. We give the product identity and its
telescoping proof below to make the dependence on the length explicit.
Blanco G\'omez \cite{blanco} discusses the linear congruence and a
transfer principle for alternating Legendre transforms. His work
\cite{franel} addresses the stronger modulus $p^{3r}$ for $E(pn,1)$
in Sun's (4.1). Our polynomial formula \eqref{Etower} has a different
scope. The central step here is to express the coefficient of index
$N-1$ of a product as a constant term in which one reciprocal factor
has an explicit coefficient congruence. The same construction treats
two independent parameters in \eqref{mixed}.
\section{Proof strategy and dependencies}
The mixed cubic and quartic sums require individual coefficients.
The square and alternating Ap\'ery sum require partial sums of
coefficients. In either case the binomial weights supply a power of
$p$ that compensates for nonprimitive indices. A formal Laurent
series then supplies the character. The exact valuations at three
use the product identity and follow from a discrete Wronskian. Figure~\ref{fig} records the
dependencies. We prove the identities and transfer estimates below.

To explain the shift in the cubic and quartic cases, let
$P$ be a Laurent polynomial and let $\CT$ denote extraction of
the coefficient of exponent zero in each variable. We require
comparisons of the form
\[
 \CT P^{pn-1}\equiv \epsilon\,\CT P^{n-1}\pmod{p^r}.
\]
Write $P^{n-1}=P^{-1}P^n$ using an integral series expansion of
$P^{-1}$. Raising $P$ to the $p$th power scales exponents by $p$
modulo $p$, while the coefficients of $P^{-1}$ supply the
multiplier $\epsilon$. The estimates of Section~\ref{gaussproof} explain why
this comparison also works when $p\mid n$.
For the general context of multivariate Gauss congruences see
Beukers, Houben and Straub \cite{bhs}. Here we work at a fixed
prime and allow the multiplier to depend on the parameter and to
vanish.
\newpage
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[node distance=6mm and 5mm,
 base/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,font=\footnotesize,text width=36mm},
 main/.style={base,thick,fill=black!7},
 ext/.style={base,dashed,draw=citeblue},
 edge/.style={-{Stealth[length=1.8mm]},thin}]
\node[ext] (prior) at (0,0) {Guo \cite{guo} and\\ Guo--Zeng \cite{gz}};
\node[base] (prod) at (0,-1.55) {Binomial identities\\ Lemma~\ref{lin}};
\node[base] (transfer) at (0,-3.1) {Two transfers\\ Lemma~\ref{transfer}};
\node[base] (gauss) at (4.65,0) {Coefficient pairing\\ Lemma~\ref{pair}};
\node[base] (luc) at (9.3,0) {Quadratic factors\\ Lemma~\ref{luc}};
\node[base] (fract) at (6.975,-1.55) {Difference of powers\\ Lemma~\ref{diff}};
\node[base] (ct) at (6.975,-3.1) {Product moments\\ Lemma~\ref{prodct}};
\node[main] (A) at (4.65,-4.85) {Theorem~\ref{main}\\ Cubes and fourths};
\node[main] (B) at (0,-4.85) {Theorem~\ref{low}\\ Degrees one and two};
\node[main] (C) at (9.3,-4.85) {Theorem~\ref{alt}\\ Alternating sums};
\node[main] (D) at (9.3,-6.4) {Corollary~\ref{den}\\ Denominators};
\node[base] (wr) at (0,-6.4) {Ap\'ery operator\\ Section~\ref{thirdproof}};
\node[main] (E) at (4.65,-6.4) {Theorem~\ref{thm:third}\\ Exact valuations};
\foreach \i/\j in {prior/prod,prod/transfer,gauss/fract,fract/ct,transfer/A,transfer/B,ct/A,A/C,C/D,wr/E}
 \draw[edge] (\i)--(\j);
\draw[edge] (luc.south) -- ++(0,-.25) |- (ct.east);
\draw[edge] (gauss.south) -- ++(0,-.25) |- (ct.west);
\end{tikzpicture}
\caption{Solid boxes denote internal steps. The dashed box credits
the earlier identities. Shaded boxes denote main results. The pairing
lemma is also used directly for the quadratic and Ap\'ery sums.
The Ap\'ery sum uses both the quadratic factor and the difference
of powers. The transfers apply to Theorems~\ref{main}--\ref{alt}.
The operator argument also uses the binomial product and the reflection
identity from Section~\ref{altproof}.}\label{fig}
\end{figure}

\section{Products and summation}
For finite or infinite sequences $c=(c_h)_{h\ge0}$ set
$\mathcal B_k(c)=\sum_{h=0}^k B_{k,h}c_h$. For $1\le j\le N$ define
\[
 W(N,j)=\binom Nj\binom{N+j-1}{j-1},\qquad
 V(N,j)=\prod_{\ell=1}^{j-1}(1-N^2/\ell^2).
\]
The identities
\begin{equation}\label{V}
 V(N,j)=(-1)^{j-1}\binom{N-1}{j-1}\binom{N+j-1}{j-1},
 \qquad W(N,j)=(-1)^{j-1}\frac Nj V(N,j)
\end{equation}
follow by multiplying the factors $(\ell-N)(\ell+N)/\ell^2$.
Both weights are integers, even when individual factors have
denominators divisible by $p$.

\begin{lem}[Product and boundary identities]\label{lin}
For commuting indeterminates $a,b$, put
\[
 Q(a,b;t)=t^{-1}(1+a+at)(1+b+bt),\qquad
 C_h(a,b)=\CT_t Q(a,b;t)^h,
\]
where $\CT$ extracts the coefficient of exponent zero. Then
\begin{align}
 D_k(a)D_k(b)&=\sum_{h=0}^k B_{k,h} C_h(a,b),\label{prod}\\
 D_k(a)^2&=\sum_{h=0}^k B_{k,h}\binom{2h}{h}\{a(1+a)\}^h.\label{sq}
\end{align}
For every sequence $c$,
\begin{align}
 \frac1N\sum_{k<N}(2k+1)\mathcal B_k(c)
   &=\sum_{j=1}^N W(N,j)c_{j-1},\label{plain}\\
 \frac{(-1)^{N-1}}N\sum_{k<N}(-1)^k(2k+1)\mathcal B_k(c)
   &=\sum_{j=1}^N V(N,j)(-1)^{j-1}c_{j-1}.\label{alternating}
\end{align}
\end{lem}
\begin{proof}
For $i,j\ge0$ write $d_{i,j,h}=\binom hi\binom hj\binom{i+j}h$.
We first verify
\[
 B_{k,i}B_{k,j}=\sum_{h=0}^{i+j}d_{i,j,h}B_{k,h}.
\]
For $i=0$ the only term is $h=j$. Put $\lambda=k(k+1)$.
The identity $(\lambda-h(h+1))B_{k,h}=(h+1)^2 B_{k,h+1}$
follows by taking successive ratios up to $h=k$ and then using
zero coefficients. Multiplication by $\lambda-i(i+1)$ reduces the
induction step to
\[
 (i+1)^2d_{i+1,j,h}=(h-i)(h+i+1)d_{i,j,h}+h^2d_{i,j,h-1},
\]
where $d_{i,j,-1}=0$. For $\max(i,j)\le h\le i+j$ divide by
$d_{i,j,h}$ and multiply by $i+j+1-h$. Both sides become
$(i+1)(h-i)(i+j+1)$ since
\[
 (h+i+1)(i+j+1-h)+h(h-j)=(i+1)(i+j+1).
\]
At $h=i+j+1$ the equality is
$(i+1)^2\binom{i+j+1}{i+1}^2=(i+j+1)^2\binom{i+j}{i}^2$.
Other indices give zero. This proves the induction.
The coefficient of $a^ib^j$ in $C_h$ is precisely $d_{i,j,h}$,
by expanding both factors and extracting $[t^h](1+t)^{i+j}$.
This proves \eqref{prod}. Setting $b=a$ gives \eqref{sq}
by taking the middle coefficient of $(1+a+at)^{2h}$.

For the two boundary identities fix $h<N$. Extend the binomial
expressions for $W$ and $V$ by zero when $N\le h$ and $j=h+1$,
and put $R_N=NW(N,h+1)$ and
$H_N=N(-1)^h V(N,h+1)$, with $R_0=H_0=0$.
For $N\ge h$ with $N>0$, factorial cancellation gives
\begin{align*}
 R_{N+1}&=\frac{(N+1)(N+h+1)}{h+1}B_{N,h},
 & R_N&=\frac{N(N-h)}{h+1}B_{N,h},\\
 H_{N+1}&=(N+h+1) B_{N,h},&
 H_N&=(N-h)B_{N,h}.
\end{align*}
The same values at $N=h=0$ are $1,0,1,0$.
Hence $R_{N+1}-R_N=H_{N+1}+H_N=(2N+1)B_{N,h}$.
Sum the first difference directly and the second after multiplication
by $(-1)^N$. Multiplying by $c_h$ and summing over $h$ gives
\eqref{plain} and \eqref{alternating}.
\end{proof}

\begin{lem}[Two transfers]\label{transfer}
Let $b_j\in\Zp$ for $j\ge1$ and $\epsilon\in\Zp$.
\begin{enumerate}
\item If $b_{pi}\equiv(-1)^{(p-1)i}\epsilon b_i\pmod{p^{1+\ord(i)}}$
for all $i\ge1$, then
\[
 \sum_{j=1}^{pn}W(pn,j)b_j\equiv
 \epsilon\sum_{i=1}^{n} W(n,i)b_i\pmod {p^r}.
\]
\item If $F(m)=\sum_{j=1}^m b_j$ satisfies
$F(pi)\equiv\epsilon F(i)\pmod{p^{1+\ord(i)}}$ for all $i\ge1$,
then
\[
 \sum_{j=1}^{pn}V(pn,j)b_j\equiv
 \epsilon\sum_{i=1}^n V(n,i)b_i\pmod{p^r}.
\]
\end{enumerate}
\end{lem}
\begin{proof}
For $(i-1)p<j\le ip$ separate out the multiples of $p$:
\[
 V(pn,j)=V(n,i)U_j,\qquad
 U_j=\prod_{\substack{1\le l<j\\ p\nmid l}}(1-p^2n^2/l^2)
      \equiv1\pmod {p^{2r}} .
\]
In the first assertion the terms $p\nmid j$ vanish modulo $p^r$ by
\eqref{V}. At $j=pi$ we have exactly
$W(pn,pi)=(-1)^{(p-1)i}W(n,i)U_{pi}$. Also
$\ord(W(n,i))\ge\max(0,r-1-\ord(i))$ by \eqref{V}.
The hypothesis on $b_{pi}$ therefore gives the required precision.

In the second assertion discard the $U_j-1$ errors and group into
blocks. With $G(i)=F(pi)-\epsilon F(i)$ the difference reduces to
\[
 V(n,n)G(n)+\sum_{i=1}^{n-1}(V(n,i)-V(n,i+1))G(i).
\]
The first term is zero modulo $p^r$. The difference of weights is
$n^2V(n,i)/i^2$, an integer of valuation at least
$\max(0,2r-2-2\ord(i))$. Adding $1+\ord(i)$ gives at least $r$,
both for $\ord(i)\le r-1$ and for $\ord(i)>r-1$.
\end{proof}

\section{A coefficient criterion for Gauss congruences}\label{gaussproof}
For a tuple $z=(z_1,\dots,z_d)$ we use iterated Laurent series over
$\Zp$, adjoining the variables in their stated order. Thus an expansion in
the last variable is bounded below and has coefficients in the ring
formed from the preceding variables. Every coefficient of a product
is a finite sum, recursively in the number of variables.
For $m\in\mathbb Z^d$ put $\nu(m)=\min_i\ord(m_i)$.
For $H=\sum h_m z^m$ we say that $H$
satisfies the coefficient congruence with multiplier $\epsilon$ if
\begin{equation}\label{condition}
 h_{pm}\equiv\epsilon h_m\pmod{p^{1+\nu(m)}}\quad(m\ne0),
 \qquad h_0=\epsilon h_0.
\end{equation}
Only integral series are used. Reduction modulo $p$ commutes with
products, so for any such series $R$ we have $R(z)^p\equiv R(z^p)\pmod p$,
where powers on tuples are componentwise. Indeed the mixed terms
occur in orbits of size $p$ under cyclic permutation, while a
constant tuple contributes a $p$th power of a coefficient.
If $X\equiv Y\pmod p$, then
\begin{equation}\label{lift}
 X^n\equiv Y^n\pmod {p^{1+\ord(n)}}.
\end{equation}
For $X-Y$ divisible by $p^e$ with $e\ge1$, each term in the expansion of
$X^p-Y^p$ in powers of $X-Y$ is divisible by $p^{e+1}$, including the last
since $pe\ge e+1$. Iterate and raise to the prime-to-$p$ part of $n$.

\begin{lem}[Pairing]\label{pair}
If $H$ satisfies \eqref{condition} and $P$ is a Laurent polynomial over $\Zp$,
then $b_n=\CT H P^n$ satisfies
\[
 b_{pn}\equiv\epsilon b_n\pmod {p^{1+\ord(n)}}.
\]
\end{lem}
\begin{proof}
By \eqref{lift} replace $P^{pn}$ by $P(z^p)^n$ modulo $p^r$.
Writing $P^n=\sum_m d_m z^m$, the remaining difference is
$\sum_m d_m(h_{-pm}-\epsilon h_{-m})$.
For $m\ne0$ choose $i$ with $\ord(m_i)=\nu(m)$.
The identity
\[
 m_i d_m=n[z^m]P^{n-1} z_i\frac{\partial P}{\partial z_i}
\]
gives $\ord(d_m)\ge\max(0,\ord(n)-\nu(m))$.
Together with \eqref{condition} this gives the claimed modulus term by
term. At $m=0$ the difference is zero.
\end{proof}

\begin{lem}[Reciprocal quadratic]\label{luc}
Suppose $p$ is odd and $c\in\Zp$. In the expansion at $u=0$,
\[
 H(u)=\frac{u}{1-cu+u^2}
\]
satisfies \eqref{condition} for $\epsilon=\leg{c^2-4}$.
\end{lem}
\begin{proof}
The coefficients $U_j=[u^j]H$ satisfy $U_0=0$, $U_1=1$,
$U_{j+2}=cU_{j+1}-U_j$ for $j\ge0$ and vanish at negative $j$.
Let $\alpha,\beta$ be the roots of $X^2-cX+1$, so
$U_j=\sum_{i=0}^{j-1}\alpha^{j-1-i}\beta^i$ for $j\ge1$,
as is verified by the recurrence.
When the discriminant is a unit, work in the free quadratic
$\Zp$-algebra $\Zp[X]/(X^2-cX+1)$, taking
$\alpha=X$, $\beta=c-X$. Then $\alpha-\beta$ is a unit.
Modulo $p$, $(\alpha-\beta)^p=(c^2-4)^{(p-1)/2}(\alpha-\beta)$.
Euler's criterion and $\alpha+\beta=c$ imply that the $p$th powers
of the two roots preserve their order if $\epsilon=1$ and interchange
them if $\epsilon=-1$. Apply \eqref{lift} with exponent $j$ to both
roots and subtract. Dividing by $\alpha-\beta$ gives
$U_{pj}\equiv\epsilon U_j\pmod{p^{1+\ord(j)}}$.
The constant submodule is a direct summand of this free algebra,
so the congruence holds over $\Zp$.

If $p\mid c^2-4$, the exact factorization
\[
 U_{pj}=U_j\sum_{a=0}^{p-1}\alpha^{j(p-1-a)}\beta^{ja}
\]
holds even for coincident roots, by multiplying the finite geometric
sums. The second factor is symmetric, hence a polynomial in $c$ and
$\alpha\beta=1$ with integral coefficients. Reducing that polynomial
with the two equal roots $c/2$ in $\mathbb F_p$ gives zero. Each factor
$p$ of the index thus gives at least one factor $p$ in $U_{pj}$, as
required for $\epsilon=0$.
\end{proof}

\begin{lem}[Difference of powers]\label{diff}
Let $H(z)$ satisfy \eqref{condition}, and let $R(z),S(z)$ be integral
iterated Laurent series. With $t$ adjoined last, the series
\[
 J(z,t)=H(z)\sum_{j\ge1}\big(R(z)^j-S(z)^j\big)t^j
\]
satisfies \eqref{condition} with the same multiplier.
\end{lem}
\begin{proof}
Only $j>0$ matters. In the coefficient $[z^{pm}t^{pj}]J$, replace
$R^{pj}-S^{pj}$ by $R(z^p)^j-S(z^p)^j$ modulo $p^{1+\ord(j)}$
using \eqref{lift}. If $e_l=[z^l](R^j-S^j)$, it remains to estimate
\[
 \sum_l e_l\big(h_{p(m-l)}-\epsilon h_{m-l}\big).
\]
Set $s=\min(\nu(m),\ord(j))$. When $\nu(m-l)\ge s$,
\eqref{condition} supplies $p^{1+s}$, also when $m=l$.
Otherwise $\nu(l)=\nu(m-l)<s$, since every component of $m$ is
divisible by $p^s$. Termwise Euler differentiation of $R^j$ and
$S^j$ as in Lemma~\ref{pair} gives
$\ord(e_l)\ge\ord(j)-\nu(l)$. The total valuation is at least
$\ord(j)-\nu(l)+1+\nu(m-l)\ge1+s$.
This proves the assertion for all indices.
\end{proof}

\section{Cubic and quartic moments}\label{mixedproof}
Write $U(u)=2+u+u^{-1}=(1+u)^2/u$, so $\CT_u U(u)^j=\binom{2j}j$.
Let $a=a_0 U(u)$ with $a_0=x(x+1)$ a unit.
From \eqref{sq} we get $D_k(x)^2=\CT_u D_k(a)$.
To express the mixed product use $b=y$.
For the fourth power use $b=a_0 U(v)$ with a second variable $v$.
In both cases
\begin{equation}\label{moments}
 c_h=\CT_{z,t} Q(a,b;t)^h,
 \qquad
 \sum_{h=0}^k B_{k,h}c_h=
 \begin{cases}
 D_k(x)^2D_k(y)&(z=u),\\
 D_k(x)^4&(z=(u,v)).
 \end{cases}
\end{equation}
Indeed the constant term in $u$ acts only on the first factor of
\eqref{prod}, and the one in $v$ only on the second.

\begin{lem}[Product moments]\label{prodct}
For $p$ odd and $a_0$ a unit the moments in \eqref{moments} satisfy
\[
 c_{pn-1}\equiv\epsilon c_{n-1}\pmod{p^r},
 \qquad
 \epsilon=\begin{cases}
 \leg{y(y-4a_0)} & (b=y),\\
 1 & (b=a_0 U(v)).
 \end{cases}
\]
\end{lem}
\begin{proof}
First study $H=1/(a-b)$. If $b=y$ then
\[
 H=\frac{1}{a_0}\frac{u}{1-(y/a_0-2)u+u^2}.
\]
The discriminant $(y/a_0-2)^2-4=y(y-4a_0)/a_0^2$ gives the desired
multiplier by Lemma~\ref{luc}. In the quartic case we take Laurent
series first in $u$, then in $v$. We obtain
\[
 H=-\frac{v}{a_0(1-uv)(1-v/u)}
   =-\frac1{a_0}\sum_{l,m\ge0}u^{l-m}v^{1+l+m}.
\]
The coefficient at $(i,j)$ is $-1/a_0$ exactly for $|i|<j$ with
$i+j$ odd, and is zero otherwise. Both the strict inequality and
the parity condition are invariant under $(i,j)\mapsto(pi,pj)$.
This proves \eqref{condition} with multiplier one.

To reach the shifted powers, expand $1/Q$ in $t$.
If $b=a_0 U(v)$ or $b=y$ with $1+y$ a unit, both $1+a$ and $1+b$
have inverses in the integral iterated Laurent ring. The leading
coefficient for $1+a$ is $a_0$ at $u^{-1}$, and likewise for $1+b$
in the quartic case. We have
\begin{align*}
 \frac1Q
 &=H\left(\frac{at}{1+a+at}-\frac{bt}{1+b+bt}\right)\\
 &=H\sum_{j\ge1}\left[
    \left(\frac{-b}{1+b}\right)^j-
    \left(\frac{-a}{1+a}\right)^j\right]t^j.
\end{align*}
If $b=y$ with $1+y$ a nonunit, then $b$ is a unit. Replace $t$ by
$1/w$ in the Laurent polynomial, preserving each constant term.
Since $a,b$ now have integral inverses, expansion in $w$ gives
\[
 \frac1{Q(a,b;1/w)}
 =H\sum_{j\ge1}\left[
 \left(-\frac{1+a}{a}\right)^j-
 \left(-\frac{1+b}{b}\right)^j\right]w^j .
\]
To check the sign, the difference of the two geometric ratios is
$(a-b)/(ab)$, so the coefficient at $w^1$ is $1/(ab)$.
In each chart Lemma~\ref{diff} gives \eqref{condition} for the inverse
of the corresponding polynomial $P$. Pair with $P^n$ in
Lemma~\ref{pair}. The exact equality $P^{-1}P^n=P^{n-1}$
in the iterated ring proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $b_j=c_{j-1}$ in Lemma~\ref{transfer}(1). The sign is one for
odd $p$ and the hypothesis is Lemma~\ref{prodct}.
By \eqref{plain} and \eqref{moments}, the mixed sums divided by their
lengths are congruent up to $\epsilon$ modulo $p^r$. Multiplying by
$pn$ adds $r$ to the precision and gives \eqref{mixed}. In the quartic
case the multiplier is one, giving \eqref{four}. The specialization
already noted gives \eqref{three}, completing Theorem~\ref{main}.
\end{proof}

\section{Linear and quadratic sums}\label{lowproof}
\begin{proof}[Proof of Theorem~\ref{low}]
For the linear case take $b_j=x^{j-1}$ in Lemma~\ref{transfer}(1).
If $x$ is a unit, $x^{p-1}\equiv(-1)^{p-1}\pmod p$, including at $p=2$.
Raising both sides to $i$ in \eqref{lift} and multiplying by
$x^{i-1}$ verifies the hypothesis for $\epsilon=1$.
By \eqref{plain}, multiplying the resulting congruence by $pn$ gives
\eqref{one}.

For the quadratic case put $a_0=x(x+1)$ and
$K_h=\binom{2h}{h}/(h+1)$. From \eqref{sq}, \eqref{plain} and
\eqref{V},
\[
 \frac{T_2(N,x)}{N^2}
   =\sum_{j=1}^N V(N,j)K_{j-1}(-a_0)^{j-1}.
\]
Here $K_h=\binom{2h}{h}-\binom{2h}{h-1}=\CT_u(1-u)U(u)^h$.
It suffices by Lemma~\ref{transfer}(2) to show
\[
 F(pn)\equiv F(n)\pmod{p^r},\qquad
 F(N)=\sum_{h=0}^{N-1} K_h(-a_0)^h.
\]
If $p\mid a_0$ the difference is divisible by $p^n$, and $n\ge r$
since $n\ge p^{r-1}\ge r$. This covers $p=2$.
Otherwise put $P=-a_0 U(u)$. The finite geometric sum gives
\[
 F(N)=\CT_u H(1-P^N),\qquad
 H=\frac{1-u}{1+a_0 U(u)}
   =\frac{u(1-u)}{a_0(1-\alpha u)(1-\alpha^{-1}u)},
 \qquad \alpha=-\frac{x}{x+1}.
\]
We have $\alpha+\alpha^{-1}=-2-1/a_0$, and $\alpha,1+\alpha$
are units. The constant coefficient of $H$ is zero. At $j\ge1$
\[
 [u^j]H=\frac{\alpha^j+\alpha^{1-j}}{a_0(1+\alpha)}.
\]
Indeed the numerator series after summing over $j$ is
$\alpha u/(1-\alpha u)+u/(1-\alpha^{-1}u)$, which after combination
has numerator $(1+\alpha)u(1-u)$. The formula holds even when
$\alpha=\alpha^{-1}=1$. Apply \eqref{lift} to
$\alpha^p\equiv\alpha\pmod p$ and to its inverse, using
$\alpha^{1-j}=\alpha(\alpha^{-1})^j$. This proves \eqref{condition}
with multiplier one. Lemma~\ref{pair} proves the assertion for $F$.
Multiplication by $(pn)^2$ after transfer gives \eqref{two}, completing
Theorem~\ref{low}.
\end{proof}

\section{Alternating Ap\'ery and Delannoy sums}\label{altproof}
\begin{proof}[Proof of Theorem~\ref{alt}]
The Ap\'ery polynomial is the diagonal
$\CT_u D_k(u)D_k(x/u)$. In \eqref{prod} take
\[
 Q=Q(u,x/u;t),\qquad c_h=\CT_{u,t} Q^h.
\]
Then $A_k(x)=\mathcal B_k(c)$, so \eqref{alternating} proves
integrality of $E(N,x)/N$ for every $p$. Suppose now $p$ is odd
and $x$ is a unit. Set $B=1+u+x/u$. Direct expansion gives
\[
 1+Q=\frac{(1+t)(B+x+xt)}t .
\]
In the iterated Laurent ring with $u$ first, $B$ and $B+x$ have
unit leading coefficient $x$. Thus
\begin{equation}\label{apery}
 \frac1{1+Q}=
 \frac1B\sum_{j\ge1}
 \left[\left(\frac{-x}{B+x}\right)^j-(-1)^j\right]t^j .
\end{equation}
Indeed subtracting $xt/(B+x+xt)$ from $t/(1+t)$ gives numerator
$Bt$ over the common denominator. The coefficients of
$1/B=u/(x+u+u^2)$ satisfy \eqref{condition} with
$\epsilon=\leg{1-4x}$. To check the scaling, write
$h_j=[u^j](1/B)$. Then $h_0=0$, $h_1=1/x$ and
$x h_{j+2}=-h_{j+1}-h_j$ for $j\ge0$.
The numbers $U_j=x^j h_j$ have $U_0=0,U_1=1$ and
$U_{j+2}=-U_{j+1}-xU_j$. Their root polynomial is $X^2+X+x$.
In the proof of Lemma~\ref{luc}, replace the trace $c$ by $-1$ and
the product $1$ by $x$. The calculation of $(\alpha-\beta)^p$ then
uses $1-4x$, and in the repeated-root case the symmetric sum is a
polynomial in $-1$ and $x$ reducing to zero at the double root
$-1/2$. These steps give $U_{pj}\equiv\epsilon U_j$
modulo $p^{1+\ord(j)}$. The unit factor $x^{-j}$ has multiplier one
by \eqref{lift}, proving the claimed assertion for $h_j$.

By Lemma~\ref{diff}, \eqref{apery} satisfies \eqref{condition}.
The exact finite identity
\[
 F(N)=\sum_{h=0}^{N-1}(-1)^h c_h
     =\CT_{u,t}\frac{1-(-Q)^N}{1+Q}
     =-\CT_{u,t}\frac{(-Q)^N}{1+Q}
\]
uses the zero constant coefficient in $t$ of \eqref{apery}.
Lemma~\ref{pair} with $P=-Q$ gives
$F(pn)\equiv\epsilon F(n)\pmod{p^r}$.
Apply Lemma~\ref{transfer}(2) with $b_j=(-1)^{j-1}c_{j-1}$,
then use \eqref{alternating}. The two signs $(-1)^{pn-1}$ and
$(-1)^{n-1}$ agree since $p$ is odd. Multiplying by $pn$ proves
\eqref{Etower}. For $p\mid N$ and $4x\equiv1\pmod p$, the multiplier
vanishes at $n=N/p$, proving \eqref{apos}. For $p\nmid N$ it suffices
that the sums are integral.

For the alternating cubic, the identity
\[
 D_k(x)=\sum_{j=0}^k\binom kj^2 x^j(1+x)^{k-j}
\]
follows by extracting the coefficient of $x^i$ on the right. It is
$\binom ki\sum_{j=0}^i\binom kj\binom ij
 =\binom ki\binom{k+i}i$ by Vandermonde's identity.
Replacing $x$ by $-1-x$ and reversing the index gives
$D_k(-1-x)=(-1)^kD_k(x)$. Thus
$L(N,x)=M(N,x,-1-x)$. The polynomial expansion \eqref{moments}
and \eqref{plain} imply integrality after division by $N$ even
when $a_0$ is a nonunit, since they use no reciprocals of $a_0$.
If $p\mid N$ and $4x\equiv-1\pmod p$, then $p$ is odd and $x$ is
a unit. When $1+x$ is a unit the character in \eqref{mixed} vanishes
because
\[
 (-1-x)(-1-x-4x(x+1))=(1+x)^2(1+4x).
\]
This proves \eqref{dneg} in that case.

If $p\mid1+x$, then $p=3$ under the preceding congruence and both
$a_0$ and $y=-1-x$ are divisible by $p$. The coefficients $c_h$ of
\eqref{moments} are divisible by $p^h$, since a term $a^ib^j$
in $C_h$ requires $i+j\ge h$. In \eqref{plain},
$\ord(W(N,j))\ge\ord(N)-\ord(j)$ by \eqref{V}, whereas
$\ord(c_{j-1})\ge j-1\ge\ord(j)$. Hence $L(N,x)/N$ is divisible
by $p^{\ord(N)}$. This proves \eqref{dneg} and Theorem~\ref{alt}.
\end{proof}

\section{The denominators at the two quarter parameters}\label{denproof}
\begin{proof}[Proof of Corollary~\ref{den}]
All odd primes are excluded from the reduced denominators by
Theorem~\ref{alt}. To determine the exact powers of two, put
$f_j=v_2(j!)$. Counting the even factors of $(2j)!$ gives
$v_2\binom{2j}j=j-f_j$. Consequently
\[
 v_2(B_{k,j})=v_2\binom{k+j}{2j}+j-f_j\ge j-f_j ,
\]
with equality at $j=k$. In $D_k(-1/4)$ the term of index $j$ has
valuation at least $-j-f_j$. The bound strictly decreases with $j$,
and is attained at $k$, so $v_2(D_k(-1/4))=-k-f_k$.
After cubing and summing with the odd weights, the last term remains
the unique term of minimum valuation. Thus
\[
 v_2(L(N,-1/4)/N^2)
 =-3(N-1+f_{N-1})-2v_2(N)
 =-3(N-1+f_N)+v_2(N).
\]

In $A_k(1/4)$ the analogous lower bound is $-2f_j$. For $k$ even
only the term $j=k$ attains $-2f_k$ since $f_k>f_{k-1}$ for even
$k>0$, and at $k=0$ the sum is one. For $k$ odd the only possible
ties occur at $j=k-1,k$. Their ratio is
\[
 \frac{4^{1-k} B_{k,k-1}^2}{4^{-k}B_{k,k}^2}=k^2,
 \qquad B_{k,k-1}=\frac{k}{2}B_{k,k}.
\]
The sum of the two terms therefore has valuation strictly greater
than $-2f_k$. In $E(N,1/4)$ the largest even $k<N$ supplies the unique
minimum $-2f_{N-1}$. Any preceding even index has smaller $f_k$,
and every odd index has valuation strictly above the corresponding
bound. Dividing by $N^2$ yields $-2f_N$. The two nonpositive
valuations give exactly the denominators of Corollary~\ref{den}.
\end{proof}

\section{The two valuations at three}\label{thirdproof}

Put $u_k=(-1)^k A_k(1)$ and $t_k=2k+1$. First we change the basis
of the Ap\'ery recurrence to construct an auxiliary sequence modulo
$27$. A boundary identity then evaluates the cubic weight. All
binomial transforms are finite at each index.

\subsection{The recurrence and its binomial basis}
For a sequence $w=(w_k)_{k\ge0}$ write
\[
 (\mathcal P w)_k=(k+1)^3w_{k+1}
 +t_k\big(17k(k+1)+5\big)w_k+k^3w_{k-1},
\]
omitting the last term at zero. We verify the classical Ap\'ery
recurrence $\mathcal P u=0$ to fix the sign, as in the recurrence
used in \cite[Lemma 2.1]{xia}. Set $F(k,j)=B_{k,j}^2$.
For $k\ge1$ put $q=k(k+1)$ and
\[
 R(j)=4t_k(2j^2-3j-4q),\qquad G(0)=0,\qquad
 G(j+1)=R(j+1)F(k,j)\quad(0\le j\le k).
\]
For $0\le j\le k$, factorial cancellation yields
\begin{align*}
 \frac{F(k+1,j)}{F(k,j)}&=\frac{(k+1+j)^2}{(k+1-j)^2},&
 \frac{F(k-1,j)}{F(k,j)}&=\frac{(k-j)^2}{(k+j)^2},\\
 \frac{G(j)}{F(k,j)}&=\frac{j^4R(j)}{(k+1-j)^2(k+j)^2}.
\end{align*}
Put $Z=(k+1-j)(k+j)=q+j-j^2$. Expanding gives
\begin{align*}
 Z^2 R(j+1)-j^4R(j)
  &=(k+1)^3(k+1+j)^2(k+j)^2\\
  &\quad -t_k(17q+5)Z^2+k^3(k-j)^2(k+1-j)^2 .
\end{align*}
Multiply by $F(k,j)/Z^2$ and sum over $0\le j\le k$.
The left side telescopes to
\[
 G(k+1)=-4(k+1)(2k+1)^2F(k,k)=-(k+1)^3F(k+1,k+1),
\]
which supplies the missing term of $A_{k+1}(1)$. Inserting alternating
signs proves the recurrence. For $k=0$ use $u_0=1$ and $u_1=-5$.

For $B_{\bullet,j}$ regarded as a polynomial in $k$ one has
\begin{equation}\label{eq:tridiag}
 \frac{(\mathcal P B_{\bullet,j})_k}{2t_k}
 =j^2 B_{k,j-1}+\big(10j(j+1)+3\big)B_{k,j}
   +9(j+1)^2 B_{k,j+1}.
\end{equation}
Here $B_{k,-1}=0$. Indeed
$B_{k,j}=\prod_{i=0}^{j-1}(k(k+1)-i(i+1))/(j!)^2$ is invariant
under $k\mapsto-1-k$, so its image under $\mathcal P$ changes sign
under this reflection. The quotient on the left is a polynomial in
$k(k+1)$ of degree at most $j+1$. It vanishes at $k=0,\ldots,j-2$,
so only the three displayed basis elements can contribute.
The coefficient of $k^{2j+3}$ before division is $36/(j!)^2$,
giving $9(j+1)^2$ for the last coefficient.
At $k=j-1$ for $j\ge1$, use
$B_{j,j}/B_{j-1,j-1}=2(2j-1)/j$ to get $j^2$.
At $k=j$, use $B_{j+1,j}/B_{j,j}=2j+1$ and
$B_{j,j-1}/B_{j,j}=j/2$ to obtain
\[
 \frac{(j+1)^3+17j(j+1)+5-j^3}{2}=10j(j+1)+3.
\]
The same computation works at $j=0$ with the missing term dropped.

Define a second operator by
\[
 (\mathcal R b)_j=(j+1)^2 b_{j+1}
    +\big(10j(j+1)+3\big)b_j+9j^2 b_{j-1},
\]
again omitting the last term at zero. For $w_k=\mathcal B_k(b)$,
collecting coefficients in \eqref{eq:tridiag} gives
\begin{equation}\label{eq:change}
 (\mathcal P w)_k=2t_k\mathcal B_k(\mathcal R b).
\end{equation}

\subsection{A homogeneous solution with controlled values}
Let
\[
 c_j=(-1)^j\sum_{a+b+d=j}\binom{j}{a,b,d}^2,
 \qquad \binom{j}{a,b,d}=\frac{j!}{a!b!d!},
\]
where $a,b,d$ are nonnegative. Then
\begin{equation}\label{eq:cidentity}
 u_k=\mathcal B_k(c),\qquad \mathcal R c=0.
\end{equation}
The first equality is the specialization at $1$ of
\cite[(2.8)]{gpol}, since grouping the multinomials according to
$a+b=\ell$ gives
$(-1)^jc_j=\sum_{\ell=0}^j\binom{j}{\ell}^2\binom{2\ell}{\ell}$
by Vandermonde's identity. For a direct proof, the reflection formula
for $D_k$ and the diagonal identity yield
$u_k=\CT_z D_k(z)D_k(-1-1/z)$. In \eqref{prod} we have
\[
 Q(z,-1-1/z;t)=-(1+z+zt)(1+z^{-1}+(zt)^{-1}).
\]
Taking the constant term of its $j$th power identifies the two
multinomial triples, giving precisely $c_j$. Equation
\eqref{eq:change} and $\mathcal P u=0$ imply $\mathcal R c=0$,
since $B_{k,k}\ne0$ makes the triangular transform injective
over the rationals.

For every $j>0$, the cyclic permutations of ordered triples
contribute in groups of three, except when $a=b=d$.
In the exceptional case the multinomial coefficient itself is
divisible by $3$, since
$\binom{3a}{a,a,a}=3\binom{3a-1}{a-1,a,a}$ for $a>0$.
Thus $3\mid c_j$ for all $j>0$. We also have
\begin{equation}\label{eq:cstep}
 c_{3j}\equiv c_j\pmod 9.
\end{equation}
In $(1+z+w)^{3j}\equiv(1+z^3+w^3)^j\pmod 3$ the coefficients
outside the triples of multiples of three vanish, so their squares
vanish modulo $9$. For the remaining triples the factorial identity
\[
 (3m)!=3^m m!\prod_{i=0}^{m-1}(3i+1)(3i+2),\qquad
 (3i+1)(3i+2)\equiv2\pmod9
\]
shows that scaling all entries of a multinomial by $3$ preserves
its value modulo $9$. The sign is unchanged as well. This proves
\eqref{eq:cstep}. Since $c_1=-3$ and $c_2=15$, we conclude
\begin{equation}\label{eq:anchors}
 v_3(c_i)=1\qquad(i=3^a\text{ or }2\cdot3^a,\ a\ge0).
\end{equation}

\subsection{An inhomogeneous solution modulo 27}
Choose $b$ by
\[
 b_0=\frac{1473477}{4689200},\qquad
 (\mathcal R b)_0=1,\qquad (\mathcal R b)_1=4,\qquad
 (\mathcal R b)_j=0\quad(j\ge2).
\]
The nonzero coefficient $(j+1)^2$ defines every next term uniquely
over $\mathbb Q$. We chose $b_0$ by imposing $b_6=0$. For this choice the following
table verifies the initial conditions. Indeed, for $d=4689200$
and $a_j=db_j$ the first row gives
$a_1+3a_0=d$, $4a_2+23a_1+9a_0=4d$ and
$(j+1)^2a_{j+1}+(10j(j+1)+3)a_j+9j^2a_{j-1}=0$ for $2\le j\le5$.
To obtain the second row multiply the first by $14$, the inverse of
$d\equiv2\pmod {27}$.
\[
\begin{array}{c|rrrrrrr}
 j&0&1&2&3&4&5&6\\\hline
 4689200 b_j&1473477&268769&-171545&125739&-98172&72900&0\\
 b_j\bmod 27&3&19&20&0&0&0&0
\end{array}
\]
We prove that $b_j\in27\mathbb Z_3$ for every $j\ge6$.
This needs an estimate because the recurrence can divide by a high
power of three. For $i\ge1$ put
$\Delta_i=c_i b_{i+1}-c_{i+1} b_i$.
The initial equations give $\Delta_1=-3/4$, and the two homogeneous
recurrences at $i\ge2$ give
\[
 (i+1)^2\Delta_i=9i^2\Delta_{i-1},
 \qquad
 \Delta_i=\frac{-3\cdot9^{i-1}}{(i+1)^2}.
\]
For $i\ge6$ and $j>i$, set $D_{i,j}=c_i b_j-b_i c_j$.
The sequence in $j$ has $D_{i,i}=0$, $D_{i,i+1}=\Delta_i$, and
satisfies the common recurrence for $j\ge i+1$. It follows that
\[
 (j!/i!)^2D_{i,j}\in3^{2i-1}\mathbb Z .
\]
Indeed the scaled sequence starts at zero and $-3\cdot9^{i-1}$.
Its recurrence has successive coefficients $-(10j(j+1)+3)$ and
$-9j^4$, both integral.

Use the increasing list $6,9,18,27,54,81,\ldots$ of indices
in \eqref{eq:anchors} starting at six. If $i$ is one of these
and $i<j\le2i$, then with $s_3(k)$ denoting the ternary digit sum,
\begin{align*}
 v_3(D_{i,j})&\ge 2i-1-2v_3(j!/i!)\\
 &=3i-j-1+s_3(j)-s_3(i)\ge i-2\ge4.
\end{align*}
Here $2v_3(k!)=k-s_3(k)$ follows by summing
$\lfloor k/3^a\rfloor$ for $a\ge1$, and $s_3(i)\le2$.
If $b_i\in27\mathbb Z_3$, then $b_i c_j\in81\mathbb Z_3$ and
$c_i b_j=D_{i,j}+b_i c_j\in81\mathbb Z_3$. Equation
\eqref{eq:anchors} yields $b_j\in27\mathbb Z_3$.
The next index in the list is at most $2i$. Starting at $b_6=0$
therefore covers all $j\ge6$.

\subsection{Boundary evaluation}
Put $w_k=\mathcal B_k(b)$. We have proved that $w_k\in\mathbb Z_3$
and
\begin{equation}\label{eq:wmod}
 w_k\equiv 3+19k(k+1)+5(k-1)k(k+1)(k+2)\pmod{27}.
\end{equation}
By \eqref{eq:change},
$(\mathcal P w)_k=2t_k(1+4B_{k,1})=2t_k^3$.
For any sequence $z$, adjacent terms cancel in
\begin{equation}\label{eq:green}
 \sum_{k=0}^{N-1}\big(u_k(\mathcal P z)_k-z_k(\mathcal P u)_k\big)
 =N^3(u_{N-1}z_N-u_N z_{N-1}).
\end{equation}
In fact the summand is the difference of the boundary expressions
at $k+1$ and $k$, with the term at zero interpreted as zero.
Taking $z=w$ and then $z_k=1$, for which
$(\mathcal P z)_k=\tfrac32 t_k(1+3t_k^2)$, gives
\begin{align}
 2J(N)&=N^3(u_{N-1}w_N-u_N w_{N-1}),\label{eq:jboundary}\\
 \tfrac32\big(E(N,1)+3J(N)\big)&=N^3(u_{N-1}-u_N).
 \label{eq:eboundary}
\end{align}

\begin{proof}[Proof of Theorem~\ref{thm:third}]
We first show $v_3(u_{N-1}-u_N)=1$ for all $N\ge1$.
Since $3\mid c_j$ for $j\ge1$, we have $u_k\equiv1\pmod3$.
Thus for $3\nmid N$ both $E(N,1)$ and $J(N)$ reduce to
$\sum_{k<N}t_k=N^2$ modulo three, using $t_k^3\equiv t_k$.
The assertion for this case now follows from \eqref{eq:eboundary}.
For $m\ge1$ we claim
\[
 u_{3m}\equiv u_m,\qquad u_{3m-1}\equiv u_{m-1}\pmod9.
\]
Indeed $B_{3m,j}$ vanishes modulo three for $3\nmid j$
by the first binomial. For $B_{3m-1,j}$ the second binomial vanishes
modulo three because the units digit of $3m-1+j$ is then smaller than that of $j$.
For $j=3h$ we have $B_{3m,3h}\equiv B_{m,h}$ and
$B_{3m-1,3h}\equiv B_{m-1,h}\pmod3$. These reductions follow
by comparing coefficients in
$(1+z)^{3a+b}\equiv(1+z^3)^a(1+z)^b$ for $0\le b<3$.
All nonconstant terms of $\mathcal B_k(c)$ have $3\mid c_j$,
so these coefficient reductions and \eqref{eq:cstep} prove the
two congruences modulo nine. Repeated division of $N$ by three
proves the asserted valuation of the difference.

Finally let $3\mid N$. Substitution of $N$ and $N-1$ in
\eqref{eq:wmod} gives
\[
 w_N\equiv w_{N-1}\equiv 3+14N^2\pmod{27},
\]
since the odd terms are $\pm(9N+10N^3)$ and the fourth-degree
term is $5N^4$. Hence
\[
 \frac{2J(N)}{N^3}\equiv(3+14N^2)(u_{N-1}-u_N)\pmod{27}
\]
by \eqref{eq:jboundary}. Both factors on the right have valuation
one, giving $v_3(J(N))=3v_3(N)+2$. Equation \eqref{eq:eboundary}
then implies $v_3(E(N,1))=3v_3(N)$ because $3J(N)$ has strictly
larger valuation. The case $3\nmid N$ was established above.
\end{proof}

\section{Examples, sharpness and scope}
At $p=n=5$ and $x=1$, $\leg{-7}=-1$. Direct substitution in the
defining finite binomial sums gives
\[
 \frac{T_3(25,1)+5T_3(5,1)}{625}\equiv4,\qquad
 \frac{T_4(25,1)-5T_4(5,1)}{625}\equiv1\pmod5 .
\]
Thus the exponent $2r$ cannot be increased uniformly, even when
$p\mid n$. The character also cannot be omitted. At $p=5,n=1,x=3$ the
cubic sum has $T_3(5,3)\equiv25\pmod{125}$ and $T_3(1,3)=1$.
The restriction on $x$ matters in the quartic assertion. For $x=0$
or $-1$, $D_k(x)^4=1$ and $T_4(p,x)-pT_4(1,x)=p^2-p$.

For the first nontrivial denominators, $N=2$ gives
$A_1(1/4)=2$ and $D_1(-1/4)=1/2$, so the two rational numbers
are $-5/4$ and $5/32$. The argument gives divisibility at all odd
primes without predicting the numerators. At $N=3$, the initial
Ap\'ery numbers $1,5,73$ give
\[
 E(3,1)=1-15+365=351=3^3\cdot13,\qquad
 J(3)=1-135+9125=8991=3^5\cdot37.
\]
These values exhibit the extra two powers of three for the cubic weight.

\section{Code and reproducibility}

The archive is available at Zenodo.
Reproducibility record: \href{https://doi.org/10.5281/zenodo.25738796}{10.5281/zenodo.25738796}.
The principal scripts in directory \texttt{06\_delannoy} are \texttt{check.py} and \texttt{verify3.py}. For the earlier CUDA comparison, see directory \texttt{05\_periods}, files \texttt{moments.cu} and \texttt{paths\_cpu.py}.
The archive also includes the recorded outputs and SHA-256 manifest.
For the common GPU residue comparison, see \texttt{gpu/vector.cu},
\texttt{gpu/run.py} and \texttt{gpu/verify.py}. The latter independently
reproduces the CUDA result using exact binomial arithmetic. The recorded
table contains 3,088 rows over 193 primes, with 23,539 unpadded residues.
This computation provides finite consistency checks.

All proofs are algebraic. The supplementary script
\texttt{check.py} evaluates the defining binomial sums by integer
arithmetic and computes the two reduced denominators with rational
arithmetic. Run \texttt{python3 check.py} with assertions enabled.
The file \texttt{checks.txt} records 33,926 successful assertions.
The six comparisons concern $T_1,T_2,T_3,T_4,E,L$ in this order.
They cover primes $p\le19$, $-2\le x\le2p$ and $pn\le243$
within the respective domains. The two valuation tests use $N=pn$
on the same grid. Independent parameter pairs for \eqref{mixed}
are checked for $p=3,5,7,11$, $1\le x\le p-2$, $-1\le y\le p$
and $pn\le121$. The denominator tests use $1\le N\le100$.
Both equalities in \eqref{v3goal} are checked for $1\le N\le729$.
A second script, \texttt{verify3.py}, checks the transforms and
boundary identities of Section~\ref{thirdproof} through $108$ and
uses the recurrence for both valuations through $6561$.
Run \texttt{python3 verify3.py} to reproduce \texttt{verify3.txt}.

A separate CUDA calculation (the \texttt{paths} kernel in
\texttt{moments.cu}) computes $D_k(x)$ as the coefficient of $s^kt^k$
in $(1-s-(1+x)t+st)^{-1}$. Indeed extracting $t^k$ first gives
$(1-s)^{-1}(1+x/(1-s))^k$, whose $s^k$ coefficient is the
defining binomial sum. The four congruences are tested for all primes $p\le97$, $1\le n\le24$, $pn\le256$ and
$-10\le x\le20$, subject to the stated conditions. The respective
counts were $6518,7626,5410,5410$, with no discrepancies. In the
cubic case 449 tests had zero character and replacing the character
by one throughout produced 2877 failures. These tests only check
finite instances.

\section{Provenance statement}
OpenAI's ChatGPT and Codex assisted with mathematical development,
literature searches, drafting, computational tests and revision.
This draft awaits human mathematical review. The proofs have not
been formally verified.

\end{document}